\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[hmargin=21mm,top=19mm,bottom=18mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{lmodern,microtype,amsmath,amssymb,mathtools,array,booktabs,needspace}
\usepackage{xcolor}
\definecolor{referenceBlue}{HTML}{337CAA}
\usepackage[unicode,colorlinks=true,linkcolor=red!82!black,
  citecolor=referenceBlue,urlcolor=referenceBlue,linktoc=all,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Qiyue Tang},pdftitle={Obstructions to Monoidal Categorification of Classical, Quantum, and Generalized Cluster Algebras}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {.5\linespacing\@plus.7\linespacing}{.25\linespacing}{\normalfont\bfseries}}
\makeatother
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{rem}[lemma]{Remark}
\newcommand{\A}{\mathcal A}

\newcommand{\C}{\mathcal C}
\newcommand{\Simp}{\mathcal S}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Bt}{\widetilde B}
\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\DeclareMathOperator{\supp}{supp}
\title[Obstructions to monoidal categorification]{Obstructions to Monoidal Categorification of\\
  Classical, Quantum, and Generalized Cluster Algebras}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\date{January 1, 2027}
\begin{document}
\begin{abstract}
In every rank at least four we give connected coefficient-free cluster algebras and generalized cluster algebras which admit no monoidal categorification by a finite-length abelian category with exact tensor product. We obtain quantum examples with principal coefficients in rank four and without coefficients in every even rank at least six. The latter have no $\Z[t^{\pm1}]$-basis containing the quantum cluster monomials and having nonnegative structure constants. This answers Question~1.1.2(1) of Qin (2012) in the negative. We also give quantum cluster algebras whose specialization at one is noncommutative.
\end{abstract}
\maketitle
\markboth{Qiyue Tang}{Obstructions to monoidal categorification}
\vspace{-1.45em}
{\small\tableofcontents}
\vspace{-.9em}

\section{Introduction}\label{intro}

Let $x$ and $y$ be cluster variables belonging to different clusters. In a monoidal categorification their product is the class of a tensor product. Its expansion in the classes of simple objects records the composition multiplicities. The same simple object may occur in several such products. We shall use a relation among products to show that the multiplicities required by two Laurent coefficients are incompatible.

\subsection{The existence problem}
Fomin and Zelevinsky introduced cluster algebras in \cite{FZ}. One motivation was to understand the multiplicative properties of canonical bases. The Laurent phenomenon allows one to compare different clusters in a common ring. Positivity arises in two ways. One may ask for nonnegative Laurent coefficients of the cluster variables, or for a basis containing all cluster monomials in which multiplication has nonnegative coefficients.

Hernandez and Leclerc \cite[Definition~2.1]{HL} introduced monoidal categorification in 2009 in their study of finite-dimensional representations of quantum affine algebras. A simple object is \emph{real} if its tensor square is simple. A simple object distinct from the unit is \emph{prime} if any tensor factorization has a trivial factor. In the original definition the cluster monomials correspond to all real simple objects and the cluster variables, including the frozen variables, to all real prime simple objects. In Proposition~2.2 of the same paper the authors used composition multiplicities to prove Laurent positivity and linear independence of cluster monomials.

Nakajima \cite[\S2.3]{Nak} used graded quiver varieties to study the bipartite case. For the positivity argument it suffices that cluster monomials go to simple classes. This one-way condition appears explicitly in Kimura and Qin \cite[\S1.2]{KQ} and in Hernandez \cite[Definition~6.2]{Her}. It leads to the following question.

\smallskip
\noindent\emph{Given a cluster algebra over $\Z$, does there exist a finite-length abelian monoidal category with tensor product exact in each variable and a ring isomorphism from the algebra to its Grothendieck ring taking every cluster monomial to a simple class?}
\smallskip

The category is allowed to depend on the algebra. The simple classes would give a basis as in the strong positivity conjecture of Fomin \cite[Conjecture~6]{Fom} and Fomin and Pylyavskyy \cite[Conjecture~9.10]{FP}. In \cite[Corollary~7.3]{Tang1} we gave coefficient-free counterexamples to the categorical question in ranks at least eight. The revised proof in \cite[Theorem~1.1(3a)]{Tang2} gives a basis obstruction starting in rank four. We give the argument in a form which also applies to polynomial exchange relations.

Chekhov and Shapiro \cite{CS} introduced generalized cluster mutations in connection with surfaces with orbifold points. Gleitz \cite{Gle} realized examples of types $C$ and $G_2$ in Grothendieck rings at roots of unity. An, Li and Luo \cite[Definition~1.1]{ALL} distinguish two versions of monoidal categorification. They require the mutable cluster monomials to give real simple classes and the mutable cluster variables to give real prime simple classes. The strong version requires both converses. They also distinguish the algebra generated by the cluster variables from the upper cluster algebra, the intersection of the cluster Laurent rings. Their construction in \cite[Theorem~5.1]{ALL} concerns generalized upper cluster algebras with independent Frobenius coefficients.

\subsection{The quantum case}
Berenstein and Zelevinsky \cite{BZ} defined quantum cluster algebras using compatible pairs of integer matrices. In 2012 Qin \cite[Question~1.1.2(1)]{Q12} asked whether one can construct an analogue of a dual canonical basis containing all quantum cluster monomials and having positive structure constants. Kimura and Qin \cite{KQ} constructed deformed Grothendieck rings for acyclic quivers. Qin \cite{Q14} studied changes of coefficients and quantization in this construction.

Kang, Kashiwara, Kim and Oh \cite{KKKO} used quiver Hecke algebras to categorify quantum unipotent coordinate algebras in symmetric type. Their definition includes a quantum monoidal seed and successive mutations given by exact sequences. In particular every quantum cluster monomial represents a simple object up to a grading shift. Cautis and Williams \cite[Definition~4.26]{CW} use the simple-class condition itself in their work on the coherent Satake category. Qin \cite[Definition~5.3]{QCat} distinguishes a cluster structure, given by an embedding, from categorification, where the map is an isomorphism, possibly after localization at the frozen variables.

For skew-symmetric exchange matrices Davison \cite{Dav} proved quantum Laurent positivity. Davison and Mandel \cite{DM} proved positivity of multiplication for quantum theta bases of the algebras spanned by the corresponding theta functions. Our question concerns the algebra generated by the cluster variables. The distinction matters here, since a decomposition into positive Laurent polynomials can require summands outside that algebra.

\subsection{Results}
Throughout, the rank is the number of mutable positions. We consider the algebra generated by the cluster variables over the indicated coefficient ring. A cluster monomial has nonnegative exponents in one cluster. In a seed with frozen variables we use the term \emph{extended cluster monomial} when their nonnegative powers are also allowed. We work with finite-length abelian monoidal categories whose tensor product is exact in each variable. Section~\ref{positive} gives the precise Grothendieck ring conditions.

\begin{main}[Classical case]\label{thmA}
For every $n\ge4$ there is a connected coefficient-free skew-symmetric cluster algebra of rank $n$ which admits no monoidal categorification in the sense of Hernandez and Leclerc by a finite-length category.
\end{main}

\begin{main}[Generalized case]\label{thmB}
For every $n\ge4$ there is a connected coefficient-free generalized cluster algebra of rank $n$ which admits neither a monoidal categorification nor a strong monoidal categorification in the sense of An, Li and Luo by a finite-length category. One exchange polynomial has degree five with all six coefficients equal to one.
\end{main}

\begin{cor}\label{corab}
For each of these algebras fix the cluster obtained by mutating $P$ in Section~\ref{families}. No isomorphism to a Grothendieck ring sends all monomials in this cluster to simple classes and the five further variables $P,D,C,F,Q_1$ of \eqref{list} to classes of objects.
\end{cor}

For the quantum results put $\N=\{0,1,\ldots\}$ and $R=\Z[t^{\pm1}]$, where $t$ is an indeterminate. We use the multiplication $\mathsf X^u\mathsf X^v=t^{u^t\Lambda v}\mathsf X^{u+v}$ and the compatibility convention $\Bt^t\Lambda=(dI\ \ 0)$, $d>0$. Set
\begin{equation}\label{M}
 M=\mat{0&0&-2&2\\0&0&2&-2\\2&-2&0&0\\-2&2&0&0}.
\end{equation}

\begin{main}[Quantum case]\label{thmC}
For every compatible pair with principal part $M$, the quantum cluster algebra has no $R$-basis with structure constants in $\N[t^{\pm1}]$ containing, up to powers of $t$, all extended cluster monomials. Any subset of the frozen variables may be inverted.
\end{main}

\begin{cor}\label{corc}
For $d=2$ the algebra without frozen inverses in Theorem~\ref{thmC} has no monoidal categorification in the sense of Kang, Kashiwara, Kim and Oh. For every $d$, no isomorphism as in \cite[Definition~4.26]{CW} exists, either before or after inverting the frozen variables. The obstruction also applies if the isomorphism is required only after localization as in \cite[Definition~5.3]{QCat}.
\end{cor}

\begin{main}[No frozen variables]\label{thmD}
In every even rank $n\ge6$ there is a connected coefficient-free skew-symmetric quantum cluster algebra with no $R$-basis containing the cluster monomials up to powers of $t$ and having structure constants in $\N[t^{\pm1}]$. The exchange matrix can be taken unimodular for $n\ge8$.
\end{main}

\begin{cor}\label{cord}
These coefficient-free examples admit no graded monoidal categorification taking cluster monomials to simple classes up to shifts.
\end{cor}

Theorem~\ref{thmD} answers \cite[Question~1.1.2(1)]{Q12} for general quantum cluster algebras in the negative. The absence of frozen variables removes the choice of a coefficient convention. A further consequence of the calculation concerns the specialization question discussed by Geiss, Leclerc and Schr\"oer \cite[\S1]{GLS}. In Section~\ref{spec} we exhibit nonzero commutators in the specialization at $t=1$.

\section{Simple classes and positive multiplication}\label{positive}

A \emph{word} is an ordered product of cluster variables, with repetitions allowed. We include the empty product. In the presence of frozen variables we also allow their nonnegative powers. A basis of a ring as an abelian group is called \emph{positive} if every product of two basis elements is a nonnegative integral combination of the basis elements.

Let $\C$ be a category as in Section~\ref{intro}. Its Grothendieck group $K_0(\C)$ is generated by classes $[L]$ with the relation $[L]=[L']+[L'']$ for each short exact sequence $0\to L'\to L\to L''\to0$. Exactness in each variable makes $[L][N]=[L\otimes N]$ well defined. The class of any object is the sum of the classes of its composition factors. Conversely the multiplicity of each simple object is additive on exact sequences by the Jordan--H\"older theorem. These multiplicities are the coordinate maps of a positive basis indexed by the isomorphism classes of simple objects.

In the graded setting the grading shift is an exact autoequivalence acting by a central unit. It permutes the simple classes. If the shift acts by $t^m$ with $m>0$, extend scalars from $\Z[t^{\pm m}]$ to $R$. The elements
\[
 t^j[S]\qquad(0\le j<m,\ S\ \text{simple up to isomorphism})
\]
form an additive basis since $1,t,\ldots,t^{m-1}$ form a basis for the scalar extension. Multiplication by $t$ permutes this basis, and products remain positive by reducing the shift exponent modulo $m$. In a deformation with an $R$-basis of simple classes and structure constants in $\N[t^{\pm1}]$, all $t^j[S]$, $j\in\Z$, give the same properties.

A graded categorification in the sense used below gives an $R$-algebra isomorphism to the extended Grothendieck ring under which each extended cluster monomial has the form $t^j[S]$ for a simple $S$ and $j\in\Z$. In the localized version the map is an embedding with this property and becomes an isomorphism after inverting the frozen variables.

For a Laurent polynomial $f$, write $\supp f$ for the set of exponent vectors with nonzero coefficient. In a quantum torus we count the power of $t$ as part of the coefficient.

\begin{lemma}\label{clear}
Let a commutative algebra in a rational function field have a positive basis containing every monomial of a fixed cluster. Suppose $W$ has nonnegative basis coordinates and is Laurent in this cluster. Each basis element occurring in $W$ has a Laurent expansion with nonnegative coefficients supported in $\supp W$.
\end{lemma}
\begin{proof}
Choose a cluster monomial $D$ clearing the denominators of $W$. Distinct monomials in $DW$ are distinct basis elements by algebraic independence. If $s$ occurs in $W$, the basis coordinates of $Ds$ are bounded below by zero and above by those of $DW$. Hence $Ds$ is a polynomial with the asserted bounds. Divide by $D$.
\end{proof}

For quantum cluster algebras we shall use the same argument on the left. To cover localization we shall keep the additive basis of the original Grothendieck ring throughout the calculation.

\section{Two families of commutative algebras}\label{families}

\subsection{The seeds}
For an integer $c$ put $[c]_+=\max(c,0)$, and use this notation entrywise for vectors. The mutation $B^{\prime}=\mu_k(B)$ of a matrix $B=(b_{ij})$ at a mutable position $k$ is given by
\begin{equation}\label{mut}
 b'_{ij}=\begin{cases}
 -b_{ij}& i=k\text{ or }j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+&\text{otherwise}.
 \end{cases}
\end{equation}
In this section $B$ denotes the matrix of exponents of the two end terms. Fix $\ell\ge1$. Take algebraically independent variables $a,b,P,q_1,\ldots,q_\ell$ over $\Q$. The submatrix on $a,b,P,q_i$ is
\begin{equation}\label{pent}
 \mat{0&1&-5&3\\-1&0&5&-3\\5&-5&0&0\\-3&3&0&0}
\end{equation}
for each $i$, and the entries between the $q_i$ are zero. This matrix is skew-symmetric and its graph is connected. We use position names also after the variables at those positions change.

At a cluster $\mathbf x$ put $U_k^\pm=\prod_i x_i^{[\pm b_{ik}]_+}$. A mutation keeps $x_i$ for $i\ne k$ and replaces $x_k$ by $x'_k$ with $x_kx'_k=U_k^++U_k^-$, except for the following choice at $P$. Fix one of
\[
 \theta_0(X,Y)=X^5+Y^5,\qquad
 \theta_1(X,Y)=\sum_{j=0}^5 X^jY^{5-j}.
\]
At $P$ use $x_Px'_P=\theta((U_P^+)^{1/5},(U_P^-)^{1/5})$ with that choice of $\theta$. Each step is involutive. Write $\A_\theta$ for the $\Z$-algebra generated by the variables in all clusters so obtained. The choice $\theta_0$ gives the classical algebra of \cite[\S5]{Tang2}.

Call $a,b$ the inner positions and the others outer. Put $w_P=5$, $w_{q_i}=3$. The row and column at an outer position $r$ stay divisible by $w_r$, and the entry between distinct outer positions $r,s$ stays divisible by $w_rw_s$. Indeed every correction in \eqref{mut} is zero or a signed product of entries in the indicated row and column. Thus both fifth roots are ordinary monomials. In the convention of \cite[Definitions~2.1--2.3]{ALL}, for $\theta_1$ the matrix is $B\Delta^{-1}$, where $\Delta$ has diagonal entry $5$ at $P$ and $1$ elsewhere. Its left symmetrizer is $5\Delta^{-1}$, since $5\Delta^{-1}B\Delta^{-1}$ is skew-symmetric. Mutation replaces the matrix by $\mu_k(B)\Delta^{-1}$. The coefficient strings consist of ones, so reversal fixes them.

\subsection{Gradings}
For a row $g$ of degrees with $gB=0$, both end terms in every exchange have the same degree. Each intermediate term has this degree as well. The new degree is determined by
\begin{equation}\label{balance}
 g_k+g'_k=\sum_i[b_{ik}]_+g_i=\sum_i[-b_{ik}]_+g_i.
\end{equation}
To see that balance persists, let $L$ be the identity with column $k$ replaced by $-e_k+[B_{\bullet k}]_+$, where $e_k$ is the $k$th unit column. Then $L^2=I$, $g'=gL$ and \eqref{mut} gives $B'=LBL^t$. In particular $g'B'=0$.

Use the following degrees, with $1\le i\le\ell$ and $\delta_{ij}$ the Kronecker delta.
\begin{equation}\label{grades}
\begin{array}{c|ccc}
 &a,b&P&q_j\\ \hline
 U&1&1/5&0\\
 V_i&-1&0&\delta_{ij}/3\\
 h=2U+\ell^{-1}\sum_i V_i&1&2/5&1/(3\ell)
\end{array}
\end{equation}
For example, column $a$ gives $-1+5/5=0$ for $U$ and $1-3/3=0$ for $V_i$. Column $b$ gives the opposite equalities, and the outer columns use $g_a=g_b$. In the rest of this section degree means $h$-degree.

\subsection{Inner mutations}
An inner orbit consists of all seeds obtainable from a given seed by inner mutations. We identify seeds under simultaneous interchange of the inner labels. Write $\lambda=|b_{ab}|$, which is constant on an inner orbit. When $\lambda=0$ the two mutations commute. When $\lambda=1$ the orbit is a pentagon. We verify the latter assertion including the outer columns.

Order the inner labels so that $b_{ab}=1$. Mutate the first and interchange the two labels. The inner block stays $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$, and the inner entries of each outer column change by
\[
 (u,v)\longmapsto (v+\min(0,u),-u).
\]
The map sends the rays through $(0,1),(1,0),(0,-1),(-1,0),(-1,1)$ successively to one another and back to the first. It is linear on each cone between successive rays. Its fifth power is therefore the identity. The initial matrix has rank two, since the sum of its inner rows and all outer rows are multiples of $(1,-1,0,\ldots,0)$. Congruence preserves rank. Consequently in a block matrix $\left(\begin{smallmatrix}J&H\\-H^t&K\end{smallmatrix}\right)$ the Schur complement $K+H^tJ^{-1}H$ vanishes, so the whole matrix returns.

Now put $(u,v)=(y_a,y_b)$, where $y_k=U_k^+/U_k^-$. The same step sends $(u,v)$ to $(uv/(1+u),1/u)$. Indeed mutation inverts the first ratio, and the other is multiplied by $U_a^+/(U_a^++U_a^-)$ by \eqref{mut}. The successive first coordinates are
\[
 \frac{uv}{1+u},\quad\frac{v}{1+u+uv},\quad
 \frac1{u(1+v)},\quad\frac1v,\quad u.
\]
The second coordinate then equals $v$. Each ratio determines the other inner variable, since its exponent is $1$ or $-1$ and the outer variables are fixed. Thus five steps return the seed up to the interchange. In particular a shortest inner path has length at most two for $\lambda=1$.

Set $q=q_1$ and $z=\prod_i q_i^3$. The following variables occur along the paths $a,b,ab,P,q_i,aP,bP$, respectively, starting at \eqref{pent}.
\begin{equation}\label{list}
\begin{aligned}
 D&=(P^5+bz)/a,& E&=(P^5+az)/b,& C&=(D+z)/b=(E+z)/a,\\
 p&=\theta(a,b)/P,& Q_i&=(a^3+b^3)/q_i,\\
 F&=\theta(D,z)/P,& I&=\theta(E,z)/P.
\end{aligned}
\end{equation}
The table records the outer columns along the initial pentagon. The two entries in parentheses are the inner entries in the indicated order. The next column is the entry in row $P$ of the $q_i$-column.
\begin{equation}\label{ptable}
\begin{array}{c|rrr|cc}
 \text{pair}& P&q_i&b_{Pq_i}&x'_P&q_i x'_{q_i}\\\hline
 (a,b)&(-5,5)&(3,-3)&0&p&a^3+b^3\\
 (D,b)&(5,0)&(-3,-3)&15&F&(bD)^3+P^{15}\\
 (D,C)&(5,0)&(-6,3)&15&F&D^6+P^{15}C^3\\
 (E,C)&(-5,0)&(6,-3)&-15&I&E^6+P^{15}C^3\\
 (E,a)&(-5,0)&(3,3)&-15&I&(aE)^3+P^{15}
\end{array}
\end{equation}
For example, mutation at $a$ adds $5\cdot3$ to $b_{Pq_i}$ and subtracts $1\cdot5$ from $b_{bP}$. The next mutation subtracts $1\cdot3$ from $b_{a q_i}$ and leaves $b_{Pq_i}$ unchanged. Mutation at the first position then subtracts $5\cdot6$ from $b_{Pq_i}$. The fourth mutation leaves it unchanged. All $q_i$ have the same inner entries, so no edge between them is created. The third and fourth inner exchanges give $DE=P^5 C+z^2$ and $Ca=E+z$, as is also seen from \eqref{list}.

The degrees of $D,E,C$ are $1,1,0$. All replacements at $P$ have degree $23/5$. The replacements at $q_i$ have degree $3-1/(3\ell)$ in the first row and $6-1/(3\ell)$ in the other rows. Thus every outer mutation on this orbit strictly increases the degree at its position.

\subsection{Growth along mutation paths}
Two positions are adjacent when the entry between them is nonzero. Mutations at nonadjacent positions commute by \eqref{mut} and the exchange rule. An outer mutation is an ascent if the new degree is at least the old one, and a descent if the new degree is at most the old one. At a seed with nonnegative degrees, for a descent at $r$ of old degree $H$, every neighbor of degree $x$ satisfies
\begin{equation}\label{neighbor}
 w_r x\le 2H.
\end{equation}
In fact one sum in \eqref{balance} includes the neighbor with multiplicity at least $w_r$. The same bound holds for an ascent with $H$ its new degree.

\begin{lemma}\label{innergrowth}
Suppose an ascent at $r$ from an inner orbit with nonnegative degrees produces degree $H>0$. The next inner orbit has nonnegative degrees. Along a shortest inner path following the ascent, move any commuting initial steps before the ascent. When $\lambda=0$, put all commuting steps first. Every new inner degree on the remaining path is at least
\[
 c_rH,\qquad c_r=w_r-4/w_r.
\]
\end{lemma}
\begin{proof}
Commuting steps leave the $r$-column and its exchange unchanged. The first remaining step is adjacent to $r$. If the old and new inner degrees are $x,x'$, then
\[
 x\le 2H/w_r,\qquad x'\ge w_rH-x.
\]
In particular $x'\ge x$. For $\lambda=0$ this argument applies separately to each remaining step. For $\lambda\ge2$, the other inner degree $y$ satisfies $x+x'\ge2y$, so $x'\ge y$. In the alternating sequence starting with $y,x'$, each subsequent degree is at least twice its predecessor minus the preceding degree by \eqref{balance}. Inductively the sequence is nondecreasing.

For $\lambda=1$ there can be just one more step. If the position of $y$ was adjacent to $r$ at the start, then $y\le 2H/w_r$ and its replacement has degree at least $x'-y\ge c_rH$. Otherwise mutate first at the position of degree $y$, commuting this mutation past the ascent. The position of $x$ remains adjacent to $r$ with the same entry. Mutating at the position of degree $x$ now gives the fifth variable of the pentagon, which is also the second new variable on the original path. Its degree is at least $w_rH-x$. This proves the bound, and all variables retained from the previous orbit have nonnegative degree.
\end{proof}

\begin{lemma}\label{descents}
On an inner orbit with nonnegative degrees and positive outer degrees, two outer descents can be moved past commuting inner steps to the same seed. There they coincide or commute.
\end{lemma}
\begin{proof}
Minimize the inner distance between the descents by such moves. Let their positions be $r,s$ and their old degrees $H,K$. If the distance is positive, the first inner step must be adjacent to $r$ and the last to $s$. For $\lambda=0$ either order is available when there are two steps, so both steps must meet both ends. The estimates in the proof of Lemma~\ref{innergrowth} use at the starting seed only nonnegativity, the bound \eqref{neighbor} and nonnegativity after a preliminary commuting inner flip. These hold here for the descent at $r$. Thus the last new inner degree is at least $c_rH$ and at most $2K/w_s$. Reading the same path backwards gives $c_sK\le2H/w_r$. Multiplication contradicts $w_i c_i=w_i^2-4\ge5$. At a common seed distinct adjacent positions would give $w_rw_s H\le2K$ and $w_rw_s K\le2H$, also impossible.
\end{proof}

Measure a path by its number of outer mutations, allowing inner mutations freely. On a shortest path from the initial orbit to any orbit every outer step is an ascent, and every orbit visited has nonnegative degrees with positive outer degrees. To prove this, induct on the outer length. The first step is covered by \eqref{ptable}. If the last step were a strict decrease, it and the reverse of the preceding ascent would be descents on the intervening orbit. By Lemma~\ref{descents} they can be brought to the same seed. Equal steps cancel. Distinct steps commute, so we can make the strict decrease first, in contradiction to induction on the shorter prefix. Commuting a step past an inner mutation leaves its source and target orbits unchanged. Hence all these paths still have the same terminal orbit, and each prefix is shortest to its orbit. Lemma~\ref{innergrowth} now proves the degree assertions.

\begin{prop}\label{small}
Every variable has nonnegative degree. Every variable of degree at most $9$, apart from $p,F,I$, can be obtained without mutating $P$. The variables of degree at most $4$ belong to
\[
 a,b,D,E,C,P,\ q_i,Q_i\qquad(1\le i\le\ell).
\]
\end{prop}
\begin{proof}
Choose a path with the fewest outer steps ending at a seed containing the desired variable. It is shortest to its terminal orbit. If there is no outer step, the assertion follows from the initial pentagon. Suppose there is at least one. For consecutive outer steps at $r,s$ producing degrees $H,K$, minimize the intervening inner distance by commuting steps past either end and taking shortest inner paths between the resulting endpoints. If a segment remains, its first and last steps meet $r$ and $s$, respectively. Lemma~\ref{innergrowth} and \eqref{neighbor} give
\begin{equation}\label{stepbound}
 K\ge (w_s/2)c_r H\ge (5/2)H.
\end{equation}
At distance zero, equal positions cancel, adjacent positions give $2K\ge w_rw_sH$, and nonadjacent positions commute. Thus either we can interchange the steps, preserving the two new variables, or \eqref{stepbound} holds.

Each interchange preserves the terminal seed up to inner relabeling. A step producing the smallest outer degree can therefore be moved past all its predecessors, since the strict growth bound would be impossible at any obstruction. By \eqref{ptable} every new outer degree is at least $8/3$. A step producing the largest can likewise be moved to the end. Shorten the final inner segment and move its commuting prefix before this last step. The target was absent immediately before the last outer step by minimality. Hence it is produced by that step or by a subsequent inner step of degree at least $c_rH>H$. In particular all new outer degrees are bounded above by the degree of the target.

If the target has degree at most $9$ and a step at $P$ occurs, it can be moved to the beginning. An obstruction to doing so would force its degree to be at least $(5/2)(5/3)(8/3)=100/9$. It thus produces $p,F$ or $I$. Move this same step to the end. An obstructing successor would have degree at least $(3/2)c_P(8/3)>9$, and any new inner target after it would have degree at least $c_P(8/3)=56/5$. Hence the target is the variable it produces.

For a target of degree at most $4$, a last outer step, if present, must produce the target since $(5/3)(8/3)>4$. It can be moved to the beginning by \eqref{stepbound}. Only the first row of \eqref{ptable} at $q_i$ gives a possibility. The initial inner orbit consists of the five pairs in \eqref{ptable} with $P,q_i$ unchanged.
\end{proof}

\section{An alternating sum of coefficients}\label{projection}

Use the cluster $(a,b,p,q_1,\ldots,q_\ell)$ obtained by mutating $P$. Put
\[
 m_i=a^ib^{-1-i}\quad(i\in\Z),\qquad
 \pi(f)=\sum_{i\in\Z}[m_i pz^5/q]f\, m_i
\]
for a Laurent polynomial in this cluster, where $[m]f$ denotes the coefficient of the monomial $m$. Recall that $q=q_1$.

\begin{lemma}\label{zero}
If $f\in\A_\theta$ is Laurent in this cluster, then $\pi(f)(-1,1)=0$.
\end{lemma}
\begin{proof}
The monomials selected by $\pi$ have multidegree
\begin{equation}\label{delta}
 (U,V_1,\ldots,V_\ell)=(19/5,2/3,1,\ldots,1),
 \qquad h=43/5-1/(3\ell).
\end{equation}
Indeed $U(p)=24/5$ and $V_j(p)=-5$. Conversely, in this multidegree exponent one on $p$ forces the $a,b$ exponents to sum to $-1$ and the exponent on $q_j$ to be $15-\delta_{1j}$. Thus $\pi$ extracts the coefficient of $p$ in this component and divides by $z^5/q$.

Express $f$ as an integral linear combination of words and retain the part of degree \eqref{delta}. This can be done before expansion in the chosen cluster. Each variable is a quotient of homogeneous polynomials by \eqref{balance}, so multiplying by a common homogeneous denominator separates the degrees. For an individual word take the coefficient of $p$ in its expansion at $p=\infty$ over $\Q(a,b,q_1,\ldots,q_\ell)$.

Along a path avoiding mutation at $P$, all variables are regular at $P=0$ over this field. Those outside position $P$ remain nonzero there. Indeed at each step at least one exchange monomial omits $P$, and evaluation at positive values of the remaining initial variables gives a positive numerator and denominator by induction. Since $P=\theta(a,b)/p$, a product of such variables has zero coefficient of $p$. By Proposition~\ref{small} and $2(23/5)>9$, the remaining words have the form $pW,FW,IW$, with
\[
 h(W)=4-1/(3\ell)<4.
\]
Every factor of $W$ belongs to the short list in Proposition~\ref{small}. If $P$ occurs then $W_0=W|_{P=0}=0$. Otherwise $W_0$ is a Laurent polynomial in $a,b,\mathbf q$, where $\mathbf q=(q_1,\ldots,q_\ell)$.

At $P=0$ we have $D=bz/a$, $E=az/b$ and $C=(a+b)z/(ab)$. Symmetry and homogeneity give $\theta(bz/a,z)=(z/a)^5\theta(a,b)$, and likewise with $a,b$ interchanged. The three coefficients of $p$ are therefore
\[
 W_0,\qquad (z/a)^5W_0,\qquad (z/b)^5W_0,
\]
respectively. In the first case $U(W)=-1$. Only $C$ on the short list has negative $U$-degree, so $C$ occurs. In the other cases $U(F)=U(I)=-1/5$, $V_1(F)=V_1(I)=5$, and $(U+V_1)(W)=-1/3$. Now $(U+V_1)(Q_i)=-\delta_{1i}/3$ and $D,E,C$ all have $(U+V_1)$-degree one. Hence $Q_1$ occurs. Both $C|_{P=0}$ and $Q_1=(a^3+b^3)/q$ vanish at $(-1,1)$. All the remaining factors are regular there. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thmA}, \ref{thmB} and Corollary~\ref{corab}]
Write $Q=Q_1$. Consider the four words
\[
 A=aFQ,\qquad L_j=pD^j C z^{4-j}/q\quad(1\le j\le3).
\]
All powers of the $q_i$ in $z^{4-j}/q$ are nonnegative. These words are Laurent in the chosen cluster. For $F$, subtract $\theta(bz/a,z)$ from $\theta(D,z)$ before dividing by $P$. The difference is divisible by $P^5$ in $\Z[a^{\pm1},b,\mathbf q,P]$, since $D-bz/a=P^5/a$. Thus $F$ is $(z/a)^5p$ plus a polynomial in $P$ with Laurent coefficients. Substituting $P=\theta(a,b)/p$ proves the assertion. The computation of the leading terms gives
\begin{equation}\label{images}
 \pi(A)=a^{-4}(a^3+b^3)=m_{-4}+m_{-1},\qquad
 \pi(L_j)=(b/a)^j(a+b)/(ab)=m_{-j-1}+m_{-j}.
\end{equation}

We next express $A-L_1+L_2-L_3$ as a sum of words with zero projection. Temporarily take $a,b,C,z$ to be indeterminates and put
\[
 D=bC-z,\quad H=aD-bz,\quad K=D^2-Dz+z^2.
\]
Multiplication of $A-L_1+L_2-L_3$ by $Pq$ gives the first two terms in
\[
 N=a(a^3+b^3)\theta(D,z)-\theta(a,b)CDzK-HD^4(a^3+b^3).
\]
Here $-Dz^3+D^2z^2-D^3z=-DzK$. At $C=(a+b)z/(ab)$ we have
\[
 H=0,\qquad D=bz/a,\qquad CK=(a^3+b^3)z^3/(a^3b).
\]
Consequently both of the first two unsigned terms equal
$(a^3+b^3)z^5\theta(a,b)/a^4$. As $H=abC-(a+b)z$ is primitive in $C$ over $\Z[a,b,z]$, Gauss's lemma gives $H\mid N$. At $z=0$ the identity $\theta(D,0)=D^5$ gives $N=0$. Since $z$ does not divide $H$, we obtain $N=HzJ_0$ with $J_0\in\Z[a,b,C,z]$. Returning to the cluster variables, we have $H=P^5$. Division by $Pq$ gives
\begin{equation}\label{altrelation}
 A-L_1+L_2-L_3=P^4\big(D^4Q+(z/q)J_0\big).
\end{equation}
Each word on the right is polynomial in $P$ over $\Z[a^{\pm1},b^{\pm1},q_i^{\pm1}:1\le i\le\ell]$. It is Laurent in the chosen cluster and has zero projection.

Suppose there is a positive basis containing all monomials in the chosen cluster and giving nonnegative coordinates to $P,D,C,F,Q_1$. These and the variables of the chosen cluster account for every factor in \eqref{altrelation}. Thus every individual word there has nonnegative coordinates. By Lemma~\ref{clear}, some basis element $s$ occurring in $A$ contributes to $m_{-4}$ in \eqref{images} and $\pi(s)$ is supported on $\{m_{-4},m_{-1}\}$. By Lemma~\ref{zero} it contributes to both. None of the three $\pi(L_j)$ contains both monomials. Applying Lemma~\ref{clear} to the other words of \eqref{altrelation} excludes $s$ from all of them. The coefficient of $s$ in \eqref{altrelation} gives a contradiction. Pulling back the simple classes would give just such a basis. Taking $\ell=n-3$ proves the three assertions.
\end{proof}

\section{The square with double arrows}\label{square}

We turn to the matrix $M$ in \eqref{M}. In Sections~\ref{square}--\ref{spec} the variables $a,b,p,q$ are the four initial variables for $M$, in that order. Let $\A_0$ be its classical coefficient-free cluster algebra. Put
\[
 S=a^2+b^2,\qquad T=p^2+q^2.
\]
Assign bidegree $(1,0)$ to $a,b$ and $(0,1)$ to $p,q$. Both degree rows annihilate $M$. Total degree is the sum of the two degrees. In addition, record the four exponents modulo two. All entries of every mutated matrix are even by \eqref{mut}, so both exchange terms have parity zero. Thus each variable has the parity of the initial variable at its position.

\begin{lemma}\label{one}
Every cluster variable of $\A_0$ has positive total degree. The variables of degree one are the entries of the pairs $X_j$, $j\in\Z$, given by
\begin{equation}\label{pairs}
 X_0=(a,b),\quad X_1=(p,q),\qquad
 X_{j-1,k}X_{j+1,k}=X_{j,1}^2+X_{j,2}^2\quad(k=1,2).
\end{equation}
\end{lemma}
\begin{proof}
We recall the degree argument of \cite[\S4.1]{Tang2}. Along a shortest path to a seed each mutation produces a degree at least the old degree at its position and at least the largest neighboring degree. To prove this by induction let these last two numbers be $d_0,r$. At the first mutation of a position $d_0=1$ and there is a neighbor, since a disconnected matrix stays disconnected under mutation and mutation is involutive. At a repeated mutation there must have been an intervening mutation adjacent to this position at the time of that step. Otherwise we could commute and cancel the two mutations. The last such step produced a degree at least $d_0$ by induction. The subsequent steps leave the row at our position unchanged, so the neighbor remains and its degree is unchanged. Thus $r\ge d_0$ in either case. By evenness and \eqref{balance} the new degree is at least $2r-d_0\ge r$.

A step giving degree one commutes with an immediately preceding step giving higher degree. Indeed the positions must be distinct and nonadjacent by the preceding bound. Move the higher-degree steps to the end of a shortest path to a seed containing a prescribed degree-one variable. The variable is present before those steps, so a shortest such path uses only degree-one steps.

Mutating $a$ creates an entry of absolute value four between $p$ and $q$, since the correction has magnitude $2\cdot2$. Mutating $b$ next cancels this entry and changes $M$ to $-M$. The same calculation applies starting with any position, and also with $-M$. After the first mutation neither position of the opposite pair can give degree one, since the numerator has degree at least four. Only the partner is available without backtracking. Immediately repeating the same pair would allow a cancellation by commutation. Alternating the two pairs in either direction now gives \eqref{pairs}, including both possible partial steps. Conversely the recurrence keeps all degrees equal to one.
\end{proof}

Let $\tau$ interchange the two entries of a pair, $\alpha=S/(pq)$ and $\beta=T/(ab)$. For all integers $r$,
\begin{equation}\label{closed}
 X_{2r}=\alpha^{r(r-1)}\beta^{r^2}\tau^r(a,b),\qquad
 X_{2r+1}=\alpha^{r^2}\beta^{r(r+1)}\tau^r(p,q).
\end{equation}
For $j=2r$ the product on the left of \eqref{pairs} is
$\alpha^{2r(r-1)+1}\beta^{2r^2}pq$, and for $j=2r+1$ it is
$\alpha^{2r^2}\beta^{2r(r+1)+1}ab$. These are the two sums of squares on the right, and the initial pairs determine the sequence in both directions. In particular $X_j$ has bidegree $(1-j,j)$.

\begin{lemma}\label{slice}
For $f\in\A_0$ of bidegree $(0,2)$ and parity $(0,0,1,1)$, the coefficient $[p^{-1}q^3]f$ is divisible by $S^2$ in $\Z[a^{\pm1},b^{\pm1}]$. If it is of the form
\[
 c_- b^2/a^2+c_0+c_+a^2/b^2,
\]
then $c_-=c_+$. The same conclusions hold over $\Q$.
\end{lemma}
\begin{proof}
Retain the indicated homogeneous component of a word expression for $f$. Each surviving word needs at least one factor at each of $p,q$ by parity. Both have degree one and there are no other factors by Lemma~\ref{one}. Their indices are $2r+1,2s+1$, and the bidegree gives $r+s=0$. If $r=0$ the product is $pq$. Otherwise \eqref{closed} gives the factor $S^{2r^2}$, proving divisibility even after coefficient extraction. Multiplying the displayed expression by $a^2b^2$ gives a homogeneous polynomial of degree four. Since $S$ is coprime to $ab$, this polynomial is a scalar multiple of $S^2$.
\end{proof}

\section{Three products in a quantum torus}\label{products}

\subsection{Conventions}
For an extended exchange matrix $\Bt$ of size $m\times n$ and an integral skew-symmetric matrix $\Lambda$ of size $m$, compatibility means
$\Bt^t\Lambda=(D_0\ \ 0)$ with $D_0$ positive diagonal. The first $n$ positions are mutable. In particular $D_0$ symmetrizes the principal part, since $\Bt^t\Lambda\Bt$ is skew-symmetric. For a connected skew-symmetric principal part this forces $D_0=dI$. The based torus is the free $R$-module on $\mathsf X^u$, $u\in\Z^m$, with
\[
 \mathsf X^u\mathsf X^v=t^{\Lambda(u,v)}\mathsf X^{u+v},\qquad \Lambda(u,v)=u^t\Lambda v.
\]
We use $x_j=\mathsf X^{e_j}$. For pairwise quasi-commuting elements $Y_i$ with $Y_iY_j=t^{2l_{ij}}Y_jY_i$, write
\[
 [Y_1\cdots Y_s]=t^{-\sum_{i<j}l_{ij}}Y_1\cdots Y_s .
\]
For variables in a seed, this is the based monomial with the given exponents, also for negative powers. Mutation at $k$ replaces $x_k$ by
\begin{equation}\label{qmu}
 \mathsf X^{-e_k+[\Bt_{\bullet k}]_+}+\mathsf X^{-e_k+[-\Bt_{\bullet k}]_+}
\end{equation}
in the current torus. The exchange matrix changes by \eqref{mut}, and the new form is $L^t\Lambda L$ with column $k$ of $L$ as in Section~\ref{families}, using the full column of $\Bt$. The new variables and their inverses generate the next torus inside the same skew field \cite[\S4]{BZ}.

Denote by $\A^+$ the $R$-algebra generated by all cluster variables and the frozen variables. We write $\A$ when any specified frozen inverses are adjoined and $\A^{\rm loc}$ when all are adjoined. By the quantum Laurent phenomenon \cite[Corollary~5.2]{BZ} these algebras lie in every seed torus. Specializing $t=1$ in the initial torus sends each cluster variable to its classical counterpart. Indeed multiply \eqref{qmu} by the old variable first, specialize, and cancel its nonzero image. Nonvanishing follows inductively by evaluating at positive initial values. Setting the frozen variables to one as well gives the coefficient-free exchange relations.

\subsection{Principal coefficients}
Start with
\begin{equation}\label{principal}
 B_*=\binom{M}{I_4},\qquad
 \Lambda_*=\mat{0&-I_4\\ I_4&-M}.
\end{equation}
Block multiplication gives $B_*^t\Lambda_*=(I_4\ \ 0)$. Use initial variables $a,b,p,q$ and frozen variables $e,f,h,i$, in that order. In this section upper case letters denote quantum cluster variables or products as indicated below. The four single mutations give
\[
\begin{aligned}
 A&=[a^{-1}ep^2]+[a^{-1}q^2],&
 B&=[b^{-1}p^2]+[b^{-1}fq^2],\\
 P&=[p^{-1}a^2]+[p^{-1}hb^2],&
 Q&=[q^{-1}ia^2]+[q^{-1}b^2].
\end{aligned}
\]
Mutating $a$ and $b$ changes the principal part to $-M$. The new frozen columns at $p$ and $q$ are $(0,2,1,0)^t$ and $(2,0,0,1)^t$. Indeed in \eqref{mut} the $p,q$ entries in rows $e,f$ gain the positive parts of the corresponding entries in rows $a,b$, respectively. The replacements at $p$ and $q$ from this seed are
\[
 F=[p^{-1}hf^2A^2]+[p^{-1}B^2],\qquad
 V=[q^{-1}A^2]+[q^{-1}e^2i B^2].
\]
Put
\begin{equation}\label{words}
 X=FQ,\quad Y=QF,\quad Z=f^2PV,\qquad u=ef,\quad v=hi,\quad N=fpq.
\end{equation}
Both $u$ and $v$ commute with all frozen variables since $M$ kills $(1,1,0,0)^t$ and $(0,0,1,1)^t$. Let $\mathcal W$ be the $R$-span of $u^m v^n N$ for $m,n\ge0$.

\begin{lemma}\label{relation}
With multipliers acting on the left we have
\begin{equation}\label{quantrel}
 t^8(X-Y)+u^2(t^8Y-X)-(t^8-1)t^4Z\in\mathcal W.
\end{equation}
For the exponents
\[
 m_+=(2,-2,-1,3\,;\,0,2,0,1),\qquad
 m_-=(-2,2,-1,3\,;\,0,2,1,0),
\]
the coefficients in $X,Y$ are respectively $(1,1)$ at $m_+$ and $(t^4,t^{-4})$ at $m_-$. In each product these are the unique exponents with the indicated mutable parts. The exponent $m_+$ occurs in none of $u^2X,u^2Y,Z$ and the generators of $\mathcal W$.
\end{lemma}

\begin{proof}
We give the product calculation. Write $c_0=c_2=1$ and $c_1=t+t^{-1}$. In $A^2,B^2$ let $k$ count the choices of a term containing $p^2$. The two different summands of $A$ have pairing of absolute value one, as do those of $B$. The two orders in the mixed term give $c_1$. Thus $k=0,1,2$ gives coefficient $c_k$ in each of the following four parts, with subscripts indicating the squared factor.
\begin{equation}\label{parts}
\begin{array}{c|rrrr|rrrr}
 &a&b&p&q&e&f&h&i\\\hline
 F_A&-2&0&2k-1&4-2k&k&2&1&0\\
 F_B&0&-2&2k-1&4-2k&0&2-k&0&0\\
 V_A&-2&0&2k&3-2k&k&0&0&0\\
 V_B&0&-2&2k&3-2k&2&2-k&0&1
\end{array}
\end{equation}
For instance the frozen exponents in $F_A$ consist of $k$ copies of $e$ together with $hf^2$. The normalizing power cancels the pairings between the square and the other factors, since changing a summand in $A$ or $B$ changes its exponent by a column of $B_*$ orthogonal to those factors.

Write $P_a,P_b$ and $Q_a,Q_b$ for the summands containing $a^2,b^2$, respectively. For exponents written in two blocks the pairing is
\begin{equation}\label{pair}
 \Lambda_*((x,y),(x',y'))=y^tx'-x^ty'-y^tMy'.
\end{equation}
The following entries are the additional powers of $t$ in the products, before multiplication by $c_k$.
\[
\begin{array}{c|rr}
 &Q_a&Q_b\\\hline
 F_A&2k&4\\
 F_B&0&4-2k
\end{array}
\qquad
\begin{array}{c|rr}
 &V_A&V_B\\\hline
 f^2P_a&-2k&-4\\
 f^2P_b&0&2k-4
\end{array}
\]
For the first table denote a row of $F$ in \eqref{parts} by $(x,y)$ and use subscripts for its coordinates. Pairing with $Q_a$ gives $(2y_e-y_i)-x_q-2y_e+2y_f$, and pairing with $Q_b$ gives $2y_f-y_i$. For the second table the pairing of $f^2$ with either summand of $P$ is zero. Write $(x,y)$ now for a row of $V$. Since $y_h=0$, the two pairings with $f^2P_a$ and $f^2P_b$ are $2x_b-2y_e+4y_i$ and $2x_b+x_p-2y_e+4y_i$, respectively. Reversing the order in the first table changes all signs.

For clarity, group the resulting exponents by $r=-1,0,1$ and $k=0,1,2$. In position $(r,k)$ use a formal monomial $\xi^m\eta^n$ to record the based monomial with exponent
\begin{equation}\label{index}
 (2r,-2r,2k-1,3-2k\,;\,m,2-k+m,n,r+n).
\end{equation}
In particular left multiplication by $u$ acts on the entries by $\xi$, since the first two mutable exponents sum to zero. Left multiplication by $v$ acts by $t^2\eta$. With $G(s)=(1,(t+t^{-1})s,s^2)$ we obtain
\begin{equation}\label{prodtable}
\renewcommand{\arraystretch}{1.2}
\begin{array}{c|ccc}
 &r=-1&r=0&r=1\\\hline
 X&t^4\eta G(\xi)&\eta G(t^2\xi)+t^4G(t^{-2})&G(1)\\
 Y&t^{-4}\eta G(\xi)&\eta G(t^{-2}\xi)+t^{-4}G(t^2)&G(1)\\
 Z&\eta G(\xi)&G(t^{-2}\xi)+t^{-4}\xi^2\eta G(t^2)&t^{-4}\xi^2G(1)
\end{array}
\end{equation}
For instance $F_AQ_b$ gives $t^4 c_k\xi^k\eta$ in the first column, and $F_AQ_a$ gives $t^{2k} c_k\xi^k\eta$ in the middle column.

To verify \eqref{quantrel}, omit the middle entry $k=1$ of the column $r=0$. In this position every term is an $R$-multiple of $u^m v^n N$ with $m,n\ge0$. In the other positions the three rows are
\[
 t^4H+J,\qquad t^{-4}H+J,\qquad H+t^{-4}\xi^2J,
\]
where
\[
 H=(\eta G(\xi),(1,0,\xi^2\eta),0),\qquad
 J=(0,(\eta,0,1),G(1)).
\]
Substitution cancels both $H$ and $J$. Finally $m_+,m_-$ are the two outer entries with $k=0$ in the first row. At $r=1$ each of $u^2X,u^2Y,Z$ has the extra factor $\xi^2$, and $\mathcal W$ has only $r=0$. This proves every assertion.
\end{proof}

\section{Coefficients and localization}\label{coeff}

\subsection{Changing the frozen rows}
Let $B_C=\binom{M}{C}$ be any extended matrix with $B_C^t\Lambda=(dI_4\ \ 0)$. Here $C$ has $s$ rows, and its columns are $C_a,C_b,C_p,C_q$. Denote the target based monomials by $\mathsf Y^m$ and the source monomials of \eqref{principal} by $\mathsf X^m$. Define an additive map on the source torus by
\begin{equation}\label{change}
 P_C(x,y)=(x,Cy),\qquad
 \Phi(t^j\mathsf X^m)=t^{dj}\mathsf Y^{P_Cm}.
\end{equation}

\begin{lemma}\label{transport}
Each expression $\Phi(X),\Phi(Y),\Phi(Z)$ from \eqref{words} is a power of $t$ times a frozen Laurent monomial on the left of a word in the corresponding target cluster variables. The same assertion holds for the images of $u^2X,u^2Y$ and $u^m v^nN$ with $m,n\ge0$. The map $P_C$ is injective on the union of the supports of all these source expressions.
\end{lemma}
\begin{proof}
Grade the source torus by $\Z^8/B_*\Z^4$. Since $P_CB_*=B_C$,
\[
 \Omega=P_C^t\Lambda P_C-d\Lambda_*
 \quad\text{satisfies}\quad B_*^t\Omega=0.
\]
Thus for homogeneous elements $U,V$ of degrees $\gamma,\gamma'$,
\begin{equation}\label{twist}
 \Phi(U)\Phi(V)=t^{\Omega(\gamma,\gamma')}\Phi(UV).
\end{equation}
This follows on monomials by subtraction of the two pairings, and then by addition because the difference depends only on the degrees. In particular a normalized product maps to the normalized product of the images. Indeed if $UV=t^{2l}VU$, the new commutation exponent divided by two is $dl+\Omega(\gamma,\gamma')$, exactly compensating the factor in \eqref{twist}. This applies to each pair of factors of a normalized product. All four single mutations are homogeneous since their two exponents differ by a column of $B_*$. For the rows in \eqref{parts}, let $b_j^*$ denote column $j$ of $B_*$. Increasing $k$ by one adds $b_a^*$ in the $A$ rows and $-b_b^*$ in the $B$ rows. At fixed $k$, the first row minus the second and the third minus the fourth are, respectively,
\[
 b_p^*+k(b_a^*+b_b^*),\qquad -b_q^*+(k-2)(b_a^*+b_b^*).
\]
This proves homogeneity for $F,V$ as well.

Here are the shifts in the exchange relations. Set $n_j=[-C_j]_+$. The two frozen exponents in the image of the single mutation at $j$ are $C_j,0$, whereas the actual exponents are $[C_j]_+,n_j$. Their common difference is $-n_j$. Translating both terms by a frozen vector gives the normalized product with the corresponding frozen monomial, since the exchange column pairs to zero with frozen vectors.

After mutation at $a,b$, the new frozen columns at $p,q$ are, by \eqref{mut},
\[
 C'_p=C_p+2[C_b]_+-2n_a,\qquad C'_q=C_q+2[C_a]_+-2n_b.
\]
In the image of $F$ the frozen shifts relative to the factors $[p^{-1}A_{\rm tar}^2]$ and $[p^{-1}B_{\rm tar}^2]$, where the subscript denotes the target single mutation, are
\[
 C_p+2C_b-2n_a,\qquad -2n_b .
\]
Their difference is $C'_p$. For $V$, taking the $B_{\rm tar}^2$ part first, the shifts are $C_q+2C_a-2n_b$ and $-2n_a$, with difference $C'_q$. Thus in each case the shifts differ from the two actual frozen exponents by a common vector. The same orthogonality argument in this seed gives a single normalized frozen multiple of the target variable. This proves the word assertion by \eqref{twist}, since frozen variables quasi-commute with every variable reached by mutation.

Let $\nu=(0,0,1,1\,;\,0,1,0,0)$ be the exponent of $N$. For each exponent $(x,y)$ of \eqref{index} we have
\[
 M(y-(0,1,0,0)^t)=(2r,-2r,2k-2,2-2k)^t=x-(0,0,1,1)^t.
\]
The exponent vectors of $u,v$ are sums of the first two and the last two columns of $B_*$, respectively. All supports therefore lie in $\nu+B_*\Z^4$. On this coset $P_C$ is injective because $B_C$ has full column rank by compatibility.
\end{proof}

Only finitely many generators $u^m v^n N$ occur in \eqref{quantrel}. Choose one based frozen monomial $L$ with sufficiently large nonnegative exponents so that, in every expression of Lemma~\ref{transport} used in this relation, the frozen multiple after left multiplication by $L$ has nonnegative exponents. Such a choice is possible by taking a coordinatewise maximum of the finitely many required corrections. Denote $L\Phi(X),L\Phi(Y)$ by $W_X,W_Y$. All terms obtained from $u^2X,u^2Y,Z$ and the individual generators of $\mathcal W$ will be called $W_j$. Thus
\begin{equation}\label{linear}
 t^{8d}(W_X-W_Y)=\sum_j r_j W_j,\qquad r_j\in R.
\end{equation}
Each $W$ is a power of $t$ times a word. For $\ell_L$ the exponent of $L$, put $b_\pm=\ell_L+P_Cm_\pm$. Only $W_X,W_Y$ contain $b_+$, by injectivity in Lemma~\ref{transport}. At $b_-$ their respective coefficients are
\begin{equation}\label{distinct}
 t^{\Lambda(\ell_L,P_Cm_-)}t^{4d},\qquad
 t^{\Lambda(\ell_L,P_Cm_-)}t^{-4d}.
\end{equation}
In either word the exponents $b_\pm$ are still unique over their first four coordinates. The other possible first four coordinates with $p,q$ exponents $-1,3$ are $(0,0,-1,3)$.

\subsection{The comparison of simple classes}
Let $\sigma$ denote specialization in the target torus at $t=1$ and at all frozen variables equal to one. By Section~\ref{products}, $\sigma(\A^{\rm loc})\subseteq\A_0$.

\begin{prop}\label{local}
Let $K$ be an $R$-algebra with a positive additive basis $\Simp$ permuted by $t$. There is no $R$-algebra embedding $\kappa:\A^+\to K$ satisfying the following conditions.
\begin{enumerate}
\item The based monomials of the initial extended cluster with nonnegative exponents map into $\Simp$.
\item The four target variables corresponding to $F,Q,P,V$ have nonnegative coordinates under $\kappa$.
\item There is a ring homomorphism $\rho:K\to\A_0$ such that $\rho\kappa=\sigma$ on $\A^+$.
\end{enumerate}
\end{prop}

\begin{proof}
Take a based monomial $D=\mathsf Y^\omega$ with $\omega\ge0$ such that $DW$ has only nonnegative exponents for all the words in \eqref{linear}. The elements $t^j\kappa(\mathsf Y^m)$ for $j\in\Z$, $m\ge0$ are distinct members of $\Simp$, by injectivity and the additive independence of the corresponding torus monomials with their powers of $t$. Every $\kappa(W)$ has nonnegative coordinates by the first two conditions. Hence, for any $s\in\Simp$ occurring in $\kappa(W)$, the coordinates of $\kappa(D)s$ lie between zero and those of $\kappa(DW)$. In particular
\[
 \kappa(D)s=\kappa(P_s)
\]
for a unique polynomial $P_s$ in nonnegative based monomials with coefficients in $\N[t^{\pm1}]$, possibly zero. It depends only on $s$ and $D$. In the torus set $L_s=D^{-1}P_s$. Left multiplication by a based monomial translates the support and changes each coefficient by a power of $t$. Thus $L_s$ is Laurent nonnegative and $\supp L_s\subseteq\supp W$ whenever $s$ occurs in $\kappa(W)$. Applying $\rho$ and cancelling $\sigma(D)$ gives
\begin{equation}\label{retract}
 \sigma(L_s)=\rho(s)\in\A_0.
\end{equation}

Suppose $s$ occurs in $\kappa(W_X)$ or $\kappa(W_Y)$ and $b_-\in\supp L_s$. The support in \eqref{index} shows that $\sigma(L_s)$ has bidegree $(0,2)$ and parity $(0,0,1,1)$. Its $p^{-1}q^3$ coefficient is
\[
 c_- b^2/a^2+c_0+c_+a^2/b^2,\qquad c_->0.
\]
Positivity prevents cancellation upon specialization. Lemma~\ref{slice} gives $c_+=c_->0$. The uniqueness over the mutable exponent implies $b_+\in\supp L_s$.

Project additively onto those $s\in\Simp$ for which $\kappa(D)s$ contains some $t^j\kappa(\mathsf Y^{\omega+b_+})$. This projection commutes with $t$ since $t$ is central and permutes $\Simp$. It kills every $\kappa(W_j)$ on the right of \eqref{linear}, by the support bound. The projected images of $W_X,W_Y$ are therefore equal. Multiply on the left by $\kappa(D)$. The projection kept every contribution at every shift of $\mathsf Y^{\omega+b_-}$, by the preceding paragraph. Thus the coefficients of $DW_X,DW_Y$ at this exponent agree. After removal of the common factor $t^{\Lambda(\omega,b_-)}$ this contradicts \eqref{distinct}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmC} and Corollary~\ref{corc}]
Suppose such an $R$-basis exists. Take $K=\A$ and all powers of $t$ times the basis elements as $\Simp$. Inclusion and $\sigma$ supply the two maps of Proposition~\ref{local}. For a graded Grothendieck ring use instead the additive basis of Section~\ref{positive} and compose the inverse isomorphism with $\sigma$. If $\kappa$ becomes an isomorphism only after localization, take the composite
\[
 K\longrightarrow K[\kappa(x_j)^{-1}:j\ \text{frozen}]
 \xrightarrow{\ \kappa_{\rm loc}^{-1}\ }\A^{\rm loc}
 \xrightarrow{\ \sigma\ }\A_0 .
\]
Its composite with $\kappa$ is $\sigma$ even when the first arrow has a kernel.

For \cite[Definitions~6.2.1, 6.2.3 and 6.2.5]{KKKO}, the ordered tensor products in a monoidal seed are simple. The exchange sequences identify mutation with the quantum exchange relation, so successive mutations give this property in every cluster. In their convention take $L_{\rm K}=-\Lambda$ and $t=q_{\rm K}^{-1/2}$ when $d=2$. Then $L_{\rm K}B_C=2\binom{I_4}{0}$, and the commutation factors are unchanged. The mutation step is \cite[Lemma~6.2.4]{KKKO}. The half-power scalar extension is the case $m=2$ of Section~\ref{positive}, with the shift reversed. For example $\Lambda=2\Lambda_*$ satisfies the numerical parity and weight conditions with all weights zero. For arbitrary $d$, changing the sign of the form and inverting the half-parameter likewise match the convention with $\Lambda\Bt$ positive on the mutable block. The simple-class requirements of \cite[Definition~4.26]{CW} and \cite[Definition~5.3]{QCat} give the same two positivity conditions directly. Here $\kappa(z)\sim[S]$ in \cite[Definition~5.3]{QCat} means equality up to a grading shift, as in \cite[\S5.1]{QCat} and the discussion after Definition~5.5.
\end{proof}

\begin{rem}\label{length}
For Grothendieck rings with multiplication induced by the tensor product, the finite-length hypothesis can be imposed locally. Suppose the simple classes are linearly independent in the Grothendieck group. It suffices that the tensor words used in \eqref{altrelation} or \eqref{linear} and their products on the left by a common clearing monomial have finite length. Indeed, if $S$ is a composition factor of a word $W$, exactness makes $\mathfrak D\otimes S$ a subquotient of $\mathfrak D\otimes W$, where $\mathfrak D$ represents the clearing monomial (up to a power of $t$ in the graded case). The comparisons then take place in the free subgroup generated by simple classes. In the graded case this subgroup is stable under shifts.
\end{rem}

\section{Coefficient-free quantum cluster algebras}\label{free}

We now make the extra positions mutable. In this section write $e_a,e_b,e_p,e_q$ for the four unit columns of $\Z^4$. Let $n\ge6$ be even and put
\begin{equation}\label{G}
 G_n=\mat{M&-C^t\\ C&J}.
\end{equation}
For $n=6$ take the rows of $C$ to be $-e_a^t,-(e_a+e_p)^t$ and take $J=0$. For $n\ge8$ take the first four rows of $C$ to be
\[
 -e_a^t,\quad -(e_a+e_b)^t,\quad -(e_a+e_p)^t,\quad -(e_a+e_q)^t.
\]
All remaining rows are $-e_a^t$. For $n\ge8$ the block $J$ is zero on the first four extra positions and is the direct sum of $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ on the remaining pairs, with all other entries zero.

Every extra position is adjacent to $a$, so $G_n$ is connected. At $n=6$ one checks by multiplication that
\[
 -2G_6^{-1}=
 \mat{0&0&0&0&2&0\\0&0&0&-1&2&0\\0&0&0&0&-2&2\\
 0&1&0&0&-2&2\\-2&-2&2&2&0&0\\0&0&-2&-2&0&0}.
\]
At $n=8$ the lower left block is unimodular by subtracting its first row from the others. Interchanging the two blocks of four columns gives determinant $(\det C)^2=1$ for $G_8$. For $n>8$ subtract the first extra row from each row beyond the eighth and do the same with the columns. This separates $G_8$ from the remaining two-by-two blocks. Hence
\[
 \Lambda=-dG_n^{-1},\qquad G_n^t\Lambda=dI_n
\]
is an integral compatible form for $d=2$ in every case and for any positive integer $d$ if $n\ge8$.

\subsection{A projection to the four-variable algebra}
Write $G=G_n$. For an exponent $m$ let $h_4(m)$ be the sum of its first four entries and let $o(m)$ count the odd entries in positions $p,q$. For every extra column $j$ we have
\begin{equation}\label{strict}
 c_j=h_4(G_{\bullet j})>s_j=o(G_{\bullet j}).
\end{equation}
Indeed the top four entries are $e_a$ or $e_a+e_k$ for $k=b,p,q$. For the first four columns both quantities vanish. On the classical Laurent ring let $\mathcal P$ retain the terms with $h_4=2$ and $o=2$ and then set all extra variables equal to one.

\begin{lemma}\label{project}
The image under $\mathcal P$ of the classical coefficient-free cluster algebra of $G$ lies in $\A_0$.
\end{lemma}
\begin{proof}
We use the classical freezing theorem of Qin \cite[Definition~4.1, Proposition~5.5 and \S5.3]{QFr}. We spell out the input in the present notation. With $\mathbf x$ the initial cluster, the separation formula \cite[Corollary~6.3]{FZ4} writes a cluster variable as
\begin{equation}\label{separation}
 \mathbf x^g\sum_{e\in\N^n} a_e\mathbf x^{Ge},\qquad a_0=1,
\end{equation}
with a finite sum. The constant term assertion follows from \cite[Theorem~1.7]{DWZ} for skew-symmetric matrices. Freezing the extra positions retains the terms with $e_j=0$ for $j>4$. By the cited proposition this part is a cluster monomial in a seed obtained by mutating only the first four positions, multiplied by an integral Laurent monomial in the newly frozen variables. Here $G$ is invertible, so both the original matrix and the retained columns have full column rank. The map denoted by $p^*$ in \cite{QFr} sends $e_j$ to the column $G_{\bullet j}$ used in \eqref{separation}.

By \eqref{strict} the retained part is the entire component of lowest $h_4$-degree. Setting the extra variables to one sends it to a nonzero cluster monomial for $M$, by specializing the exchange relations in the first four directions. In that component all terms have the same first four parities, since the entries of $M$ are even. Thus $o(g)$ is at most the number of factors in the specialized monomial, which is at most $h_4(g)$ by Lemma~\ref{one}.

For a word, add the leading exponents $g$ in \eqref{separation} and denote the sum by $g_W$. The product of the lowest components remains nonzero after specialization, and $o(g_W)\le h_4(g_W)$ since $o$ is subadditive. A term in the product with combined index $e$ satisfies
\[
 \begin{aligned}
 o(g_W+Ge)&\le h_4(g_W)+\sum_{j>4}s_je_j,\\
 h_4(g_W+Ge)&=h_4(g_W)+\sum_{j>4}c_je_j .
 \end{aligned}
\]
If any $e_j$ with $j>4$ is positive, the first number is strictly smaller than the second. Such a term is discarded. The lowest component has constant degree and first four parities, so it is kept or discarded in full. Its specialization is a product of cluster monomials in $\A_0$. Linearity on words proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmD} and Corollary~\ref{cord}]
Mutate only the first four positions of \eqref{G} when forming \eqref{linear}. The other positions play the role of the frozen rows $C$ there, since mutation of the first four columns uses only these columns. Their based monomials with nonnegative exponents are now ordinary cluster monomials. The common factor $L$ ensures that every term in \eqref{linear} is a power of $t$ times a word in the full algebra.

Suppose a basis as in Theorem~\ref{thmD} exists. Use all its $t$-translates as a positive additive basis. For the corollary use the simple classes of Section~\ref{positive} transported by the isomorphism. In either case take $\kappa$ to be the inclusion into the full algebra. Perform the clearing step in Proposition~\ref{local}. Now $Ds=P_s$ inside the full quantum torus, so $L_s=s$ belongs to the full algebra.

Specializing $t=1$ sends $s$ into the classical algebra of $G$. If $s$ occurs in $W_X$ or $W_Y$, every exponent of $s$ has $h_4=2$ and $o=2$ by \eqref{index}. Applying Lemma~\ref{project} therefore sets all the extra variables to one without discarding any term. Its result belongs to $\A_0$ and has bidegree $(0,2)$ and parity $(0,0,1,1)$. This gives exactly the membership used in \eqref{retract}. Lemma~\ref{slice} again forces every contribution at $b_-$ to contribute at $b_+$. Projecting \eqref{linear} onto the latter coordinates forces equality of the two coefficients in \eqref{distinct}, a contradiction.
\end{proof}

\section{Specialization at one}\label{spec}

The special fiber of an integral quantum cluster algebra need not be its image in the specialized torus. We give a consequence for the general specialization question in \cite[\S1]{GLS}. Geiss, Leclerc and Schr\"oer \cite[Theorem~5.1]{GLS} assume equality of the classical cluster and upper cluster algebras and a grading with finite-dimensional components. Their Conjecture~5.4 retains the equality assumption.

\begin{prop}\label{comm}
For every algebra in Theorem~\ref{thmC}, the kernel of the natural map from $\A/(t-1)\A$ to the corresponding classical cluster algebra contains a free abelian group of countably infinite rank generated by commutators. In particular the special fiber is noncommutative, also over $\Q$.
\end{prop}

\begin{proof}
Use any seed with principal part $M$. Let $F',Q'$ be the two actual variables obtained in this seed along $a,b,p$ and $q$, respectively, and put $T'=F'Q'-Q'F'$. In the seed torus $T'$ is divisible by $t-1$, since the specialized torus is commutative. We compute the two extreme coefficients of $\sigma(T'/(t-1))$, where $\sigma$ sets $t$ and the frozen variables to one in this seed.

Write $f_\pm,g_\pm$ for the exponents in $F',Q'$ giving the two extreme mutable terms. Their first four entries are
\[
\begin{array}{c|rrrr@{\qquad}c|rrrr}
 &a&b&p&q&&a&b&p&q\\\hline
 f_-&-2&0&-1&4&g_-&0&2&0&-1\\
 f_+&0&-2&-1&4&g_+&2&0&0&-1 .
\end{array}
\]
Each summand of $Q'$ has based coefficient one by mutation. Each indicated term of $F'$ comes from choosing the same summand twice in a normalized square and also has coefficient one. Including the frozen coordinates, we have
\[
 f_- - f_+=(B_C)_{\bullet p},\qquad g_- - g_+=-(B_C)_{\bullet q}.
\]
Indeed the differences in the principal model are the corresponding columns of $B_*$ with these signs, by \eqref{parts} at $k=0$ and the expression for $Q$. Lemma~\ref{transport} applies $P_C$ to the differences since the common shifts cancel. Thus
\[
 \Lambda(f_-,g_-)-\Lambda(f_+,g_+)
 =\Lambda((B_C)_{\bullet p},g_-)-\Lambda(f_+,(B_C)_{\bullet q})
 =d(g_-)_p+d(f_+)_q=4d .
\]
For either extreme pair, a pairing $j$ contributes $(t^j-t^{-j})/(t-1)$, whose value at one is $2j$. By uniqueness of the extreme terms, the coefficients $c_-,c_+$ in Lemma~\ref{slice} now differ by $8d$. The rest of the support has the indicated bidegree and parity by \eqref{index}. Thus no nonzero integral multiple of $T'/(t-1)$ can belong to $\A$, as its image under $\sigma$ would belong to $\A_0$. This proves that $T'$ represents a class of infinite order. Its image in the classical algebra vanishes.

Repeat the four mutations $a,b,p,q$ a total of $j$ times, $j\ge0$. After each repetition the principal part is again $M$ and compatibility has the same $d$. Give frozen positions bidegree zero. The initial degree rows annihilate $B_C$. Since $t$ and the frozen variables have degree zero, the rows change by $g^{\prime}=gL$ as in \eqref{balance}. Thus the two pairs after $j$ repetitions have the degrees of $X_{2j},X_{2j+1}$ in \eqref{pairs}. The corresponding $F',Q'$ have the degrees of $X_{2j+3},X_{2j-1}$. Hence the commutator has bidegree $(-4j,4j+2)$. These degrees are distinct and the ideal $(t-1)\A$ is homogeneous. The classes are therefore independent. Tensoring with $\Q$ preserves their independence.
\end{proof}

\begin{cor}
None of the algebras in Theorem~\ref{thmC} is spanned over $R$ by elements fixed up to powers of $t$ by the bar involution.
\end{cor}
\begin{proof}
Bar sends $t$ to $t^{-1}$, fixes based monomials and reverses products. Formula \eqref{qmu} and normalization show inductively that it preserves the algebra. On the proposed spanning set it would induce the identity modulo $t-1$. An anti-automorphism acting as the identity forces commutativity, contrary to Proposition~\ref{comm}.
\end{proof}

\begin{cor}\label{flat}
For the principal pair \eqref{principal}, $\A^+$ is not flat as a left module over $R[u]$. The algebra $\A^{\rm loc}$ is not flat as a left module over $R[u^{\pm1}]$.
\end{cor}
\begin{proof}
The elements $u^m v^n N$ are based monomials up to powers of $t$, with distinct exponents. Their specializations at $t=1$ are therefore linearly independent if the frozen variables are retained. The left side of \eqref{quantrel} specializes to zero in the torus. Hence each coefficient of its expansion in these generators is divisible by $t-1$ in $R$. Reducing \eqref{quantrel} modulo $t-1$ in $\A^+$ gives
\[
 (1-u^2)(FQ-QF)\in(t-1)\A^+.
\]
The same relation holds after inversion of the frozen variables. By Proposition~\ref{comm} and its proof the commutator class is nonzero in both cases. In either coefficient ring $S_0=R[u]$ or $R[u^{\pm1}]$, multiplication by $1-u^2$ on $S_0/(t-1)S_0$ is injective since $u=ef$ is an indeterminate over $R$. Tensoring this map over $S_0$ with the corresponding left module gives the noninjective map just exhibited.
\end{proof}

\end{document}